\documentclass[11pt]{article}
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\usepackage[T1]{fontenc}\usepackage{lmodern,microtype,amsmath,amssymb,amsthm,booktabs,array}
\usepackage[left=1in,right=1in,top=.81in,bottom=.80in]{geometry}
\usepackage[colorlinks=true,linkcolor=blue!50!black,citecolor=blue!50!black,urlcolor=blue!50!black]{hyperref}
\usepackage{xcolor,graphicx}
\definecolor{linkink}{HTML}{195A69}
\hypersetup{linkcolor=linkink,citecolor=linkink,urlcolor=linkink}
\usepackage[font=small,labelfont=bf,labelsep=period]{caption}
\hypersetup{pdftitle={Resonance and the range of reversible noise in a dressed trimer chain},pdfauthor={Mark Gladden - Astra models}}
\newcommand{\id}{\mathrm{id}}\newcommand{\tr}{\operatorname{Tr}}
\newcommand{\A}{\mathcal A}\newcommand{\V}{\mathcal V}\newcommand{\Lind}{\mathcal L}
\newcommand{\C}{\mathbb C}\newcommand{\I}{\mathbf 1}\newcommand{\eps}{\varepsilon}
\newcommand{\pa}[1]{\mathtt{#1}}
\newtheorem{thm}{Theorem}[section]
\newtheorem{prop}[thm]{Proposition}
\title{Resonance and the range of reversible noise in a dressed trimer chain}
\author{Mark Gladden - Astra models\\[3pt]\small EQP.ai research laboratory}\date{}
\begin{document}
\maketitle
\begin{abstract}
A primitive Gibbs sampler can use shorter jumps than any primitive reversible sampler for the same state. We dress independent trimers by a depth-one circuit on an open qubit chain; the interactions span at most three sites. At inverse temperature \(1/100\), a specified primitive irreversible sampler has jump range three. At equal couplings its stationary reverse has range five. For every nonzero real algebraic inverse temperature, the minimum primitive jump range under strict Kubo--Martin--Schwinger (KMS) symmetry is five at equal couplings and under a prescribed detuning. In either case, in every representation of a balanced generator whose jumps fit in intervals of length at most four, each nonscalar jump acts on a single dressed end trimer. At equal couplings a commuting swap Hamiltonian transports noise from one end, giving minimum range four for balance modulo coherence. Arbitrarily small prescribed detunings restore the minimum of five even with unrestricted commuting control. At inverse temperature \(1/100\), an ancilla-free five-site event has probability at least \(110224/3080025\) under the detuned forward sampler and zero under every exactly balanced range-four generator for the same target.
\end{abstract}

\section{Three different range questions}

A local generator may preserve a Gibbs state without satisfying detailed balance. Even for a fixed state, three ranges need not agree: that of a specified stationary reverse, the least range of any strictly symmetric primitive dynamics, and the least range of primitive dynamics balanced modulo a commuting coherent term. At equal couplings and inverse temperature \(\beta=1/100\), the answers below are five, five and four. The four-site construction dissipates only at one end. Why can no four-site strictly symmetric construction dissipate in the middle? Locality of individual noise operators, together with locality of their \emph{modular transforms}, leaves them no place to act there.

We use Heisenberg generators; an asterisk denotes the Schr\"odinger dual. For a faithful stationary density matrix \(\rho\), the stationary reverse \(\Lind^\sharp\) is the adjoint for \(\langle A,B\rangle_\rho=\tr(\rho^{1/2}A^\dagger\rho^{1/2}B)\). It generates a unital completely positive semigroup. We use \emph{strict} to mean \(\Lind=\Lind^\sharp\), and \emph{balanced modulo coherence} to mean \(\Lind=\mathcal S+i[K,\cdot]\), with \(\mathcal S=\mathcal S^\sharp\) a generator and \(K=K^\dagger\) commuting with \(\rho\). This latter convention is called balanced below; it does not include a separate antiunitary time reversal. The jump range is the smallest \(r\) for which there is a Lindblad representation in which \emph{each} jump is supported on one physical interval of length at most \(r\). It does not bound the Hamiltonian drift. Primitive means convergence from every state to one faithful stationary state.

Write \(n=3M\) with open ends, \(M\ge3\), and number the sites from one. Juxtaposition of Pauli letters denotes a tensor product. Define
\begin{align}
 h&=\pa{ZZI}+\pa{YYI}+\pa{IYY}+\pa{IXX},&
 G&=\tfrac15(4\pa{II}+\pa{YY}+2i\pa{XX}+2i\pa{ZZ}),\nonumber\\
 U&=\prod_{j=1}^{M-1}G_{3j,3j+1},&
 H&=U\left(\sum_{j=1}^M\lambda_j h_j\right)U^\dagger .\label{model}
\end{align}
Here \(h_j\) acts on block \(B_j=[3j-2,3j]\). The gate is the product of the commuting rotations \(e^{i\theta\pa{XX}}e^{i\theta\pa{ZZ}}\), \(\tan\theta=1/2\). Write \(\tau_b=e^{-bh}/\tr(e^{-bh})\). The target is \(\rho=U(\bigotimes_j\tau_{\beta\lambda_j})U^\dagger\).

\noindent We consider \(\lambda_j=1\), or the following detuning:
\begin{equation}
 \lambda_j=1-\eps/\sqrt{p_j},\qquad
 0<\eps\le10^{-8},\quad\eps\in\mathbb Q,\quad p_j\text{ distinct primes other than }3.
 \label{detune}
\end{equation}

\begin{thm}\label{main}
At \(\beta=1/100\), for every \(M\ge3\), the target in \eqref{model} admits the primitive irreversible sampler of Section~\ref{construction}, with intrinsic jump range three. At equal couplings its stationary reverse has intrinsic range five. For either set of couplings the minimum jump range of a primitive strictly KMS-symmetric generator is five. For primitive generators balanced modulo coherence the minimum is four at equal couplings and five under \eqref{detune}. The primitive minima for strict symmetry and for balance modulo coherence hold at every nonzero real algebraic \(\beta\). The specified forward sampler and its equal-coupling reverse are asserted here at \(\beta=1/100\).
\end{thm}

\begin{figure}[htbp]
\centering
\includegraphics[width=\linewidth]{art/trimer-support.pdf}
\caption{What a single layer of dressing can reach. In the four-trimer example, the gates \(G\) cross only the three marked block boundaries. Each line spans the physical sites available after dressing the indicated logical input; it need not be filled by every operator. The illustrated edge and end trimer each meet one gate, and the interior trimer meets two.}\label{fig:support}
\end{figure}

The homogeneous range-four upper bound uses a separate, time-independent Hamiltonian with term range at most eight. No bound on that Hamiltonian's range or strength enters the detuned lower bound. Figure~\ref{fig:support} illustrates the support count. Every Hamiltonian term in the displayed physical decomposition of \(H\) has range at most three: each logical edge meets at most one interblock gate. Across bond \(3j\,|\,3j+1\) the right-hand block's first \(\pa{ZZ}\) term contributes the nonzero physical word \(X_{3j}Y_{3j+1}Z_{3j+2}\) with coefficient \(4\lambda_{j+1}/5\). Other terms have a different middle-block Pauli or support; the internal two-site coefficients survive as well. Thus the physical interaction hypergraph is connected, although the dressed block energies commute. In the fixed four-terms-per-block decomposition, the perturbation changes the local interaction norm \(\max_s\sum_{X\ni s}\|\Delta h_X\|\) by at most \(8\eps/\sqrt2\), since at most two logical blocks touch any physical site.

Fagnola and Umanità characterize the modular action on the noise and the strict drift~\cite[Thms.~15 and~18]{fu}; Ding, Li and Lin use this structure to construct Gibbs samplers~\cite{dll}. The strict-support theorem for transverse-field Ising chains~\cite{ising} already uses positive noise covariance to constrain each individual jump. It gives an Ising minimum of \(\lfloor n/2\rfloor+1\), not a trimer result. A separate six-qubit obstruction~\cite[Thm.~1]{prev} rules out stationary dissipation on arbitrary pairs for its target without assuming balance. Guo et al.~\cite[Secs.~2--3]{guo} give a general stationary-generator construction, including local stabilizer dynamics. Here three-site stationary noise exists. Our calculation identifies the \emph{entire} four-site modular kernel; it is this boundary restriction that lets resonance change the modulo-coherence minimum without changing the strict one.

Johnson, Ticozzi and Viola characterize quasi-local frustration-free stabilization of full-rank targets~\cite{jtv}: each local term must preserve the state. We instead constrain the individual jumps of a globally balanced generator. Boundary-driven relaxation is also established: Burgarth and Giovannetti studied homogenization through a restricted bath contact~\cite{bg}, and Carlen, Huse and Lebowitz assumed a boundary dissipator in their stationary-state and uniqueness criteria~\cite{chl}. Here confinement to the boundary is proved for every admissible four-site representation. The swap dynamics attains the resulting bound at equal couplings.

\section{The local modular kernels}

Let \(\V_r\) be the linear span of all Pauli words whose first and last nonidentity factors lie in an interval of length at most \(r\), including the identity. Let \(\A_E\) be the matrix algebra on a physical interval \(E\), extended by identities. Use the normalized Hilbert--Schmidt inner product, so the Pauli words are orthonormal. Put \(S=\rho^{1/2}\), \(\A'_j=U\A_{B_j}U^\dagger\), and consider the leakage map
\[
 T_E^{(r)}:\A_E\ominus\C\I\longrightarrow\V_r^\perp,\qquad
 A\longmapsto\Pi_{\V_r^\perp}(SAS^{-1}).
\]

\begin{thm}[Confinement]\label{conf}
At every nonzero real algebraic \(\beta\), assume that either all \(\lambda_j=1\), or the \(\lambda_j\) are real algebraic and the \(2M\) numbers \(\{\lambda_j,\sqrt3\lambda_j\}_{j=1}^M\) are rationally independent. For every three-site \(E\) the leakage map \(T_E^{(3)}\) is injective. For every four-site \(E\),
\[
 \{A\in\A_E:SAS^{-1}\in\V_4\}
   =\A_E\cap(\A'_1+\A'_M).
\]
If the zero-based start \(a=\min(E)-1\) is \(0,1,2\), the right-hand space is the dressed algebra on the last \(3-a\) sites of block one. At \(a=n-6,n-5,n-4\) it is respectively the dressed algebra on the first one, two or three sites of block \(M\). All other cases contain only scalars.
\end{thm}

\paragraph{Modular arithmetic in a trimer.}
Set
\[
 Q=(\pa{YYI}+\pa{IYY}-\pa{XIX}-\pa{ZIZ})/2,\qquad R=h-Q.
\]
Multiplication of Pauli words gives \(Q^2=\I,\ R^2=3\I,\ QR=RQ\) and \(\tr Q=\tr R=\tr(QR)=0\). Thus each joint eigenspace of \(Q,R/\sqrt3\) has rank two, by expanding its product of the two sign projections. For \(b=\beta\lambda_j\), \(x=\tanh(b/2)\), \(z=\tanh(\sqrt3 b/2)/\sqrt3\), conjugation by \(e^{-bh/2}\) acts as
\begin{equation}
 A\longmapsto
 \frac{(\I-xQ)(\I-zR)A(\I+xQ)(\I+zR)}
 {(1-x^2)(1-3z^2)}.
 \label{thermal}
\end{equation}

\paragraph{Exact finite stencils.}
The table specifies lower rank certificates for \(T_E^{(r)}\). The fourth column gives minor sizes, the fifth gives determinants modulo \(1009\) in the same order as the starts. Each row of a certified minor is indexed by a forbidden output word; its columns are indexed by distinct traceless input words on \(E\). Use \(i=469,\ x=2,\ z=3\) in the residue field. Neither a denominator in \eqref{thermal} nor \(2\) or \(5\) vanishes there. This evaluates rational functions, not temperatures.

\begin{center}\small
\captionsetup{hypcap=false}\captionof{table}{Nonzero minors for the three- and four-site leakage maps (zero-based starts).}\label{tab:minors}
\renewcommand{\arraystretch}{1.12}
\begin{tabular}{@{}rllll@{}}\toprule
\(r\)&window \(n\)&starts \(a\)&minor sizes&determinants\\\midrule
3&6&0,1,2,3&63 each&898,883,266,11\\
3&9&3&63&895\\\addlinespace
4&9&0,1,2&192,240,252&266,877,91\\
4&9&3,4,5&252,240,192&886,90,714\\
4&12&3,4,5&255 each&134,840,155\\\bottomrule
\end{tabular}
\end{center}

Here is a reproducible procedure for the finite computation. The supplement takes the retained row and column labels as inputs, reconstructs the entries and determinants, and compares them with the stored certificates. It does not repeat the historical selection of the minors. For a local column word \(C\) padded by identities and a row word \(D\), expand \(U^\dagger C U=\sum c_{\bf a}P_{\bf a}\) and \(U^\dagger D U=\sum d_{\bf b}P_{\bf b}\) using the normalized two-site Pauli transfer of \(G^\dagger\). These coefficients are real rational numbers, so the trace pairing requires no complex conjugation after reduction. Form the \(64\)-word transfer \(t_{ab}=2^{-3}\tr(P_b\mathcal M(P_a))\) from \eqref{thermal}. The required entry is
\[
 \sum_{{\bf a},{\bf b}}c_{\bf a}d_{\bf b}
                 \prod_{j=1}^{n/3}t_{a_j b_j}.
\]
Direct prime-field evaluation of this formula reproduces all \(530856\) selected entries. Elimination, with row-swap signs included, gives the fourteen displayed determinants. No rank upper bound is inferred from reduction. A nonzero residue proves nonvanishing of the corresponding rational-function numerator over characteristic zero.

\paragraph{From formal nonvanishing to physical parameters.}
For \(\beta\ne0\) real algebraic, the exponentials \(e^\beta,e^{\sqrt3\beta}\) are algebraically independent over the algebraic numbers. Indeed, a polynomial relation would give a nontrivial algebraic linear combination of exponentials of the distinct algebraic numbers \(\beta(m+n\sqrt3)\), contrary to Lindemann--Weierstrass. Invertible fractional-linear substitutions give the same independence for \(x,z\). The real denominators in \eqref{thermal} are positive, so the minors do not vanish. For independent couplings use separate formal pairs \(x_j,z_j\): their minor has nonzero numerator since its diagonal specialization is the homogeneous minor. Rational independence in Theorem~\ref{conf} makes the exponents of distinct monomials in the \(2M\) corresponding exponentials distinct. The same argument applies. For \eqref{detune}, subtract from \(\sum_j(a_j+b_j\sqrt3)\lambda_j=0\), \(a_j,b_j\in\mathbb Q\), its image under the automorphism flipping just \(\sqrt{p_k}\) in the multiquadratic field. Distinct prime square classes give that automorphism. Since \(\eps\ne0\), we obtain \(a_k+b_k\sqrt3=0\) for each \(k\).

\paragraph{Saturation and geometric transfer.}
There are \(4^3-1=63\) or \(4^4-1=255\) traceless columns available. The range-three minors thus exclude any kernel. In each of the six four-site end stencils, the stated logical subalgebra dresses into \(E\); its modular image still acts on the dressed whole end trimer and hence belongs to \(\V_4\). Its traceless dimension is respectively \(63,15,3,3,15,63\), exactly the deficit in the rank lower bound. The three remaining stencils are full rank.

For three-site inputs crossing between two trimers, take those two as the window. For an end trimer take it and its neighbor, and for an interior whole trimer take it and both neighbors. For four-site end stencils take the three nearest complete trimers; for a remaining start \(a=3j+s\), \(0\le s\le2\), take four trimers starting at zero-based site \(3j-3\). Each window contains every gate touching the input. Conjugation in, followed by the product modular map, therefore leaves the exterior untouched. In conjugating out, at most two disjoint gates cross window boundaries. If a forbidden word has an endpoint on such a boundary, the traceless boundary factor has zero identity--identity coefficient after the gate. Its endpoint stays or moves outward. Thus exterior-gate conjugation \(W\) sends the whole forbidden subspace of the window to \(\V_r^\perp\). Split a window output as \(Y=Y_{\mathrm{bad}}+Y_{\mathrm{good}}\) in orthogonal forbidden and allowed Pauli coordinates, padding with exterior identities. For \(P=\Pi_{\V_r^\perp}\),
\(\langle WY_{\mathrm{bad}},PWY_{\mathrm{good}}\rangle
=\langle Y_{\mathrm{bad}},Y_{\mathrm{good}}\rangle=0\).
Hence \(\|PWY\|_2^2\ge\|Y_{\mathrm{bad}}\|_2^2\); the newly created tails cannot cancel the forbidden component. This gives the same kernel upper bounds on the full chain. The boundary subalgebras remain in the kernel; moreover every element of \(\A_E\cap(\A'_1+\A'_M)\) has modular image in \(\V_4\). These inclusions prove the asserted equality and complete Theorem~\ref{conf}.

\section{Why boundary noise forces bulk conservation}

In a traceless gauge write
\[
 \Lind(X)=\Psi(X)+K_0^\dagger X+XK_0,\qquad
 \Psi(X)=\sum_\alpha V_\alpha^\dagger X V_\alpha,\qquad
 K_0=-\Psi(\I)/2-iG_0 .
\]
Subtracting a scalar from a local jump preserves locality. The sandwich block on traceless Pauli coordinates is canonical: in the Choi matrix of the Schr\"odinger map, project both indices off the vectorized identity. The left and right multiplication terms disappear, leaving the Gram matrix of the jump vectors. Hence changes of Lindblad representation and additions of a Hamiltonian derivation cannot alter this block. For the KMS adjoint its jump vectors are those of \(W_\alpha=SV_\alpha^\dagger S^{-1}\), as follows from the defining trace inner product. They are traceless by cyclicity.

Suppose both generator and reverse have \(r\)-local jump representations. The reverse block on \(\V_r^\perp\) vanishes, so
\[
 0=\sum_\alpha|\Pi_{\V_r^\perp}W_\alpha\rangle
                     \langle\Pi_{\V_r^\perp}W_\alpha|.
\]
Positivity places each \(W_\alpha\) in \(\V_r\), not necessarily in an individual interval algebra. Applying Theorem~\ref{conf} to the original \emph{local} \(V_\alpha^\dagger\) proves that at \(r=3\) every jump vanishes, and at \(r=4\) each jump belongs to one logical boundary algebra. Every balanced generator has the same noise as its reverse since they differ by a derivation. Padding shorter intervals by identities also covers all ranges below the stated cutoff.

For strict symmetry one must also localize the drift. Work in logical coordinates, where \(S=\bigotimes_j\tau_{\beta\lambda_j}^{1/2}\). Uniqueness of the traceless sandwich block shows the CP map \(\Psi\) equals its KMS sandwich adjoint, since both use traceless jumps. Equating the remaining multiplication maps yields \(K_0 S=SK_0^\dagger\) after a scalar imaginary shift of \(K_0\). Indeed two decompositions \(A^\dagger X+XA\) can agree for all \(X\) only if their coefficients differ by an imaginary scalar. Thus, with \(A=\Psi(\I)\),
\begin{equation}
 G_0S+SG_0=\tfrac{i}{2}(AS-SA).
 \label{syl}
\end{equation}
Here \(A=A_1+A_M\) is a sum of end terms. Solve \eqref{syl} on each end separately with its own Gibbs factor. Their sum tensor identities solves the global equation, uniquely since sums of two eigenvalues of \(S>0\) are positive. Thus both the jumps and strict drift act only at the ends. All \(64^{M-2}\) dimensions of the interior matrix algebra are fixed.

If \(\Lind=\mathcal S+i[K,\cdot]\) is balanced, its symmetric generator has the same jump block and can use the same jumps. Its drift is therefore subject to \eqref{syl}. For \eqref{detune} every undressed energy
\(\sum_j\lambda_j(s_j+\sqrt3 t_j)\), \(s_j,t_j\in\{-1,1\}\), identifies the entire vector of signs by rational independence. Since \(\beta\ne0\), exponentiation to a Gibbs weight is injective on these real energies. It does \emph{not} identify a basis vector: each fiber still has dimension \(2^M\). Any \(K\) commuting with \(\rho\) preserves every sign fiber, hence commutes with all projectors of the individual signs. The full generator fixes the \(4^{M-2}\) joint interior-label projectors. This precludes primitivity without any bound on the range of \(K\).

\section{Coherent transport at equal couplings}

The upper bound five in both regimes follows by resetting every whole logical trimer independently to its own \(\tau_{\beta\lambda_j}\) and conjugating the tensor-product dynamics by \(U\). A logical reset has Schr\"odinger generator \(D_{j,*}(\sigma)=\gamma_j(\tau_j\otimes\tr_j\sigma-\sigma)\) with factors placed in site order and \(\gamma_j>0\). Its observable expectation map is an orthogonal projection for the product KMS inner product, so it is strict. These independent resets are primitive in sum, and each dressed block occupies at most five sites.

At equal couplings reset only the \emph{first} trimer to \(\tau=\tau_\beta\) and use instead
\[
 F=\sum_{j=1}^{M-1}\kappa_j\,\mathrm{SWAP}_{j,j+1},\qquad
 \Lind=D_1+i[F,\cdot],\qquad \kappa_j\in\mathbb R\setminus\{0\}.
\]
Every swap exchanges entire eight-dimensional blocks, preserving \(\tau^{\otimes M}\). The generator is balanced modulo \(F\). Reset jumps \(\sqrt{\gamma p_a}\,|a\rangle\langle b|\), where \(\tau=\sum p_a|a\rangle\langle a|\), dress onto the first four sites. Each dressed swap covers at most eight sites. The imposed coherent transport is not the thermal Hamiltonian in \eqref{model}.

For primitivity let \(\Lind X=i\omega X\) and use the faithful GNS norm for \(\sigma=\tau^{\otimes M}\), \(\|X\|_\sigma^2=\tr(\sigma X^\dagger X)\). The reset conditional expectation \(E_1 X=\I_1\otimes\tr_1(\tau_1 X)\) is orthogonal for this norm, and the coherent term is skew. Taking real parts gives \(0=-\gamma\|(\id-E_1)X\|_\sigma^2\). Thus \(X=\I_1\otimes Y\). In \([\mathrm{SWAP}_{12},X]\), expansion of the swap as \(\sum_{ab}e_{ab}\otimes e_{ba}\) shows that every off-diagonal coefficient on block one is a commutator \([e_{ba},Y]\) on block two. All vanish by the eigenvalue equation, since no other term then has an off-diagonal component on block one. The off-diagonal units generate the full matrix algebra, so \(X\) is also identity on block two. Induction gives \(X\) scalar and \(\omega=0\) for a nonzero eigenoperator. A bounded finite-dimensional channel semigroup has no peripheral Jordan blocks. This proves convergence to the unique faithful state. The range-three obstruction then makes four minimal. The boundary construction uses exact resonance; the preceding argument shows why no alternative coherent control recovers it under the stated detuning.

\section{The irreversible sampler and its specified reverse}\label{construction}

We give details of the positive trimer recipe to fix the process and its time unit. On each of the edges \(e=12,23\) take the \(15\) nonidentity two-qubit Pauli matrices padded by identities, denoted \(P_a\). With no Hamiltonian drift put
\begin{equation}
 D_{b,*}(Y)=\sum_{e,a,c} C^e_{ac}
 \left(P_a Y P_c-\tfrac12\{P_cP_a,Y\}\right),\qquad
 C^e=I_{15}+E^e. \label{recipe}
\end{equation}
Both \(E^e\) vanish except for the nine pairs in Appendix~\ref{append}, with \(E^e_{ac}=i\alpha_k,\ E^e_{ca}=-i\alpha_k\). The real coefficients solve the displayed finite stationarity system there. For \(b\in J=[1/100-10^{-10},1/100]\) it has an exact solution and both perturbation row-sum norms are less than \(17/100\); hence \(C^e>(83/100)I_{15}\). Equation~\eqref{detune} at \(\beta=1/100\) gives \(b_j=\beta\lambda_j\in J\). In logical coordinates sum the \(D_{b_j}\) and conjugate the resulting generator by \(U\). Equation~\eqref{recipe} and the stationarity equations give the exact Gibbs state. Full-rank noise on both edges generates the full trimer algebra. To see primitivity, the identity
\[
 D(X^\dagger X)-D(X^\dagger)X-X^\dagger D(X)
       =\sum_\alpha[V_\alpha,X]^\dagger[V_\alpha,X]
\]
in a faithful stationary state makes every peripheral eigenoperator commute with every jump, hence with every edge Pauli. Only scalars remain. Conjugation of the product gives a primitive chain.

Each edge jump dresses onto at most three sites. On the last two sites of a nonfinal block and the first site of the next block, dressing the logical two-site word \(\pa{XX}\) on the right edge gives \((3\pa{XXI}-4\pa{XYZ})/5\). The positive edge covariance gives a strictly positive canonical diagonal at \(\pa{XYZ}\): a positive-definite covariance cannot annihilate the coefficient vector, which has an entry \(-4/5\). This cannot be realized with range-two jumps. The specified process has intrinsic range three and is not balanced. The homogeneous product has the same relaxation gap as a single trimer (eigenvalues of the sum are sums). For the interval \(J\) the coefficients are continuous and the primitive finite-dimensional local semigroups have a uniform exponential bound \(Ce^{-gt}\) on their differences from stationary projections in diamond norm. For instance use the isolated stationary projection and a common contour to the left of zero for the remaining spectrum, by compactness. Tensor telescoping gives \(MCe^{-gt}\), without any uniform rate assertion for the swap construction.

\paragraph{A word of span five detects the stationary reverse.}
At equal couplings choose an interior trimer, padded at its two ends to five sites. Its two dressing gates are \(G_{12}G_{45}\) in these coordinates. Start with the logical edge word \(P=\pa{XXI}\), apply the modular map \eqref{thermal}, and dress. The coefficient of \(\pa{ZYZIY}\) in the resulting operator is
\begin{equation}
 m=\frac{64i}{125}\frac{x^2z+3xz^2-x-z}{(1-x^2)(1-3z^2)} .
 \label{reverseword}
\end{equation}
For example, insert \(P\) in the numerator of \eqref{thermal}, pad the result by identities, and take the normalized trace against the gate-undressed \(\pa{ZYZIY}\). This is a polynomial of bidegree at most \((2,2)\); the supplement checks the numerator at the nine points \(\{0,1,2\}^2\) over the Gaussian rationals. At \(t=1/200\), using \(s-s^3/3\le\tanh s\le s\) for \(s\ge0\), one has \(x,z\le t,\ x\ge t-t^3/3,\ z\ge t-t^3\). Hence
\[
 |m|\ \ge\ (64/125)(2t-16t^3/3)>1/200 .
\]
Transposing \(C^e\) in the modularly transformed Pauli jumps preserves its lower spectral bound. The reverse canonical diagonal at that five-site word exceeds \((83/100)(1/200)^2=83/4000000\). Additional jumps add positive diagonal weight. A generator with four-site jumps has zero there. Conversely, reverse each logical trimer generator and dress: every resulting jump fits on five sites. This proves the exact range for this particular reverse, completing Theorem~\ref{main}. It imposes no range-five bound on the reverse of an arbitrary stationary sampler.

There is also a local \emph{generator} comparison. Let \(B\) denote these five sites. Working now with Schr\"odinger maps \(T\), put \(\mathcal R_B(T)(Y)=\tr_{B^c}T(Y\otimes I_{B^c}/d_{B^c})\). Expand each jump of a four-site comparison in exterior Pauli words. The partial trace retains equal exterior indices, yielding positive jump contributions on \(B\) of range at most four. Its coherent drift contributes only a commutator. In the actual reverse the chosen block's five-site contribution is unchanged by \(\mathcal R_B\), and all other jump contributions are positive. Take \(|\Omega\rangle=32^{-1/2}\sum_{k=1}^{32}|k,k\rangle\) on \(B\) and five reference qubits. For \(P=\pa{ZYZIY}\), the unit vector \((P\otimes I)|\Omega\rangle\) is orthogonal to \(|\Omega\rangle\); left and right multiplication therefore give zero on this diagonal of the Choi difference. Each jump sandwich contributes its squared Pauli coefficient. The reverse-minus-comparison diagonal exceeds \(83/4000000\), while the trace of the Hermitian Choi difference is zero. Its positive part has trace at least this diagonal. Tracelessness doubles that lower bound for the trace norm, so the reduced-generator diamond distance exceeds \(83/2000000\). This comparison admits \emph{all} range-four generators and uses a reference system; the following comparison removes the reference but restricts the competing dynamics.

\section{A five-site finite-time event without an ancilla}

Use \eqref{detune}, \(\beta=1/100\), and an interior trimer \(j\). Its dressed observable \(Q'=UQ_jU^\dagger\) fits on the five-site interval \(B\) consisting of the trimer and its nearest outer site on each side. Prepare \((I_B+Q')/32\) on \(B\) and the maximally mixed state outside. This is a density matrix because \(Q'\) is a traceless Hermitian involution. Measure \(\Pi_-=(I_B-Q')/2\) after evolving the \emph{whole} chain.

\begin{prop}
At \(t_*=664/123201\) in the units of \eqref{recipe}, the probability of \(\Pi_-\) is at least \(110224/3080025>0.03578\) for the specified forward sampler. It is zero for every generator of jump range at most four balanced for the same detuned target, with arbitrary commuting coherent control. The reduced output trace norm distance and the corresponding five-site input/output channel diamond distance are both at least \(220448/3080025\). At equal couplings the same comparison holds for the \emph{strictly symmetric} range-four class.
\end{prop}
\begin{proof}
The appropriate comparison generator fixes \(Q'\), by boundary confinement and conservation of the interior energy label (strict confinement alone at equal couplings). Its expectation is initially one and remains so. For the forward dynamics, undressing the full input puts \((I+Q)/8\) on trimer \(j\) and the maximally mixed state on every other trimer. The dynamics is a tensor product there, so the expectation is exactly
\[
 f_b(t)=\tr\!\left[Qe^{tD_{b,*}}\big((I+Q)/8\big)\right],\quad b=\beta\lambda_j .
\]
Write \(D_b=(83/100)D_0+D_{\rm res}\), using \(D_0\) here for the two-edge complete Pauli depolarizer \(C^e=I_{15}\), and \(D_{\rm res}\) a positive-rate Lindblad generator. Each term of \(Q\) has zero partial trace over each edge. The full two-qubit Pauli twirl then gives \(D_0 Q=-32Q\). Starting in the top eigenspace of \(Q\), no unital positive Heisenberg semigroup can increase its expectation. The residual derivative is therefore nonpositive and \(f_b'(0)\le-a\) with \(a=664/25\).

Each elementary Pauli sandwich with its anticommutator correction in \eqref{recipe} has diamond norm at most two, by the triangle inequality. Thus \(\|D_{b,*}\|_\diamond\le 2(30+30\cdot17/100)=351/5=:g\). Channel contractivity gives \(|f_b''(t)|\le g^2\). Taking \(t_*=a/g^2\) in \(1-f_b(t)\ge at-g^2t^2/2\) bounds the minus probability \((1-f_b(t_*))/2\) by the stated fraction from below. The two-outcome distribution yields twice this difference in trace norm. Initializing the exterior and tracing it out defines a channel; the same input witnesses its diamond lower bound without a reference system.
\end{proof}

\begin{figure}[htbp]
\centering
\includegraphics[width=\linewidth]{art/event-bound.pdf}
\caption{A finite-time guarantee, not a simulated response. For \(u=t/t_*\) the proof gives a forward lower bound \((110224/3080025)(2u-u^2)\), shown for \(0\le u\le2\). The comparison probability is exactly zero in the indicated classes, with every jump supported on a single interval of length at most four. The arbitrary commuting drift is included only in the detuned comparison.}\label{fig:event}
\end{figure}
Figure~\ref{fig:event} plots the bound from the proof. This test compares the \emph{forward} process against exact balance. It cannot distinguish it from all four-site generators, since it itself has three-site jumps. In contrast, \eqref{reverseword} is an infinitesimal generator obstruction for the \emph{reverse} against any four-site generator. A common stationary state does not distinguish the dynamics that preserve it. Neither the range discontinuity nor the finite-time bound establishes robustness to approximate balance, an experimental way to certify exact nonresonance, or a separation growing with chain length.

\appendix
\section{The stationarity and positivity certificate}\label{append}
Put \(u=\tanh b,\ v=\tanh(\sqrt3 b)/\sqrt3,\ w=u+v,\ q=uv,\ d=u-v\). Up to a scalar the Gibbs density is \(Y=(I-uQ)(I-vR)\). The left-edge upper-triangle pairs \((a,c)\), in the order defining \(\alpha_1,\ldots,\alpha_5\), and the right-edge pairs defining \(\alpha_6,\ldots,\alpha_9\), are
\begin{align*}
 &(\pa{IXI},\pa{YZI}),\ (\pa{IXI},\pa{ZYI}),\ (\pa{IYI},\pa{XZI}),\
   (\pa{XII},\pa{ZYI}),\ (\pa{YII},\pa{ZXI}),\\
 &(\pa{IIX},\pa{IYZ}),\ (\pa{IIX},\pa{IZY}),\ (\pa{IIY},\pa{IXZ}),\
   (\pa{IXI},\pa{IYZ}).
\end{align*}
Expanding \(D_{b,*}(Y)=0\) on the ordered words
\(\pa{XXI},\pa{YYI},\pa{ZZI},\pa{IXX},\pa{IYY},\pa{IZZ},\pa{XIX},\pa{YIY},\pa{ZIZ}\)
gives \(N\alpha=c\) after division by four, where
\[
\setlength{\arraycolsep}{3.3pt}
 N=\begin{pmatrix}
0&0&-1&0&-1&0&0&0&0\\
1&-q&0&1&0&0&0&0&0\\
q&-1&-w/2&q&-w/2&0&0&0&-d/2\\
0&0&-d/2&0&0&0&0&-1&0\\
q&0&0&0&0&1&-v&0&-v\\
0&-d/2&0&0&0&v&-1&-w/2&-1\\
0&0&0&0&v&0&0&q&0\\
0&0&0&-w/2&0&-w/2&0&0&0\\
0&0&0&0&0&0&v&0&0
\end{pmatrix},\quad
 c=\begin{pmatrix}-8q\\-4w\\-8v\\-8v\\-4w\\-8q\\4d\\8q\\4d\end{pmatrix}.
\]
There are no omitted equations: both the baseline and all nine coefficient maps of \(Y\) are bilinear in \(u,v\); equality of the full \(8\times8\) matrices with these expansions is checked by direct Pauli multiplication at \(\{0,1\}^2\). These are polynomial checks, not physical-temperature samples.

For clarity, the enclosing algorithm is as follows. Start with \(b\in J\), bracket \(\sqrt3\) by consecutive rationals with denominator \(10^{19}\) and lower numerator \(17320508075688772935\), and use \(\tanh t=(e^{2t}-1)/(e^{2t}+1)\). At a nonnegative rational argument \(s\), enclose the exponential by its degree-24 Taylor sum and that sum plus \((s^{25}/25!)/(1-s/26)\). In constructing intervals round lower endpoints down and upper endpoints up to multiples of \(10^{-40}\). Apply ordinary interval Gauss--Jordan elimination to \([N\mid c]\): in the current column choose the remaining pivot of largest absolute midpoint, divide its row, and clear that column in every other row. Every pivot interval excludes zero. Using the resulting enclosures for \(\alpha\), add the maximum absolute endpoint to both corresponding edge row totals for each pair. The largest total is bounded by
\[
 \frac{199953348535884670757544076993773734091}
      {1250000000000000000000000000000000000000}
 <\frac{17}{100}.
\]
Hence Hermitian Gershgorin gives the positivity margin in Section~\ref{construction} uniformly on \(J\), not just at its endpoints. The supplement includes executable arithmetic for these enclosures, the stationary equations, the finite stencils and the five-site coefficient.

\section*{Comparison with earlier results}
Li and Lu~\cite[Lemma~5.3]{lilu} fix a matrix-unit dissipator and characterize when a Hamiltonian commuting with its invariant state connects its components through degenerate eigenspaces and restores primitivity. Aguilar~\cite[Eqs.~(1)--(3)]{aguilar} studies thermalization with dissipation confined to a prescribed subsystem and with the target Hamiltonian as drift. Here the bath is not prescribed: in every admissible four-site representation the modular kernel confines each nonscalar jump to a single end. Circuit dressing of independent local stabilizers~\cite[Sec.~5.2, Prop.~3]{jtv} explains the strict upper bound, not this lower bound.

Godrèche's directed Ising chain~\cite[Eqs.~(2.13)--(2.15)]{godreche} already has irreversible single-spin flips conditioned on one neighbor with a stationary Gibbs measure. Crooks~\cite[Eqs.~(10)--(11)]{crooks} gives the invariant-state reverse. The projected Choi test is standard~\cite[Eqs.~(1)--(2)]{wolf}; Ising-chain bounds already quantify reversal leakage for individually local quantum jumps~\cite{leak}. Bairey et al.~\cite[Sec.~II]{bairey} express local stationarity as linear constraints on generator coefficients; exact positive edge samplers at high temperature are known on finite stars~\cite{stars}. The distinction here is that the shorter positive sampler and its longer specified reverse coexist, at equal couplings, with the sharp strict and modulo-coherence minima for the same dressed trimer target.

\clearpage
\section*{AI disclosure}
This contribution contains a mix of human-written and AI-generated text. Mark Gladden directed the research at EQP AI, selected the problems, substantially developed performant research and validation methods, and oversaw the work. Astra models and generative AI assisted with mathematical derivations, literature analysis, critique, figures, and manuscript preparation. The results are presented with written proofs. No human proof verification or formalization is claimed.

\end{document}